\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Seven inverse central binomial series with trinomial coefficients},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\jj}{\mathrm{j}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\Mo}{\mathsf M}
\newcommand{\bc}[1]{\binom{2#1}{#1}}
\allowdisplaybreaks[1]
\title[Seven inverse central binomial series]{Seven inverse central binomial series with trinomial coefficients}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\subjclass[2020]{Primary 11B65; Secondary 05A10, 33C45, 40A25, 11Y60}
\keywords{Central trinomial coefficients, central binomial coefficients, series for $\pi$, Legendre polynomials, inhomogeneous differential equations, conjectures of Z.-W.~Sun}
\begin{document}
\begin{abstract}
Seven series of Z.-W.~Sun whose summands contain a generalized central trinomial coefficient $T_k(b,c)=[x^k](x^2+bx+c)^k$ divided by $\binom{2k}{k}^2$ are evaluated. Two of them form his Conjecture~10.1 of 2019, with values $5\pi/\sqrt3+6\log 3$ and $(21-2\sqrt3\,\pi-9\log 3)/12$. The other five form his Conjecture~7.10 of 2021; four of the printed values are confirmed, and the fourth one, printed as $9\pi/\sqrt2-384$, is corrected to $-384-9\pi/\sqrt2$. The proofs use a power series $U(s,t)$ in two variables and three explicit rational curves in the $(s,t)$-plane along which a combination of $U$ and two of its derivatives has the elementary derivative $1/(8(1-r^2))$, $1/(8(1+r^2))$ or $g'(r)/(32\,g(r))$ with $g$ rational. Each curve gives a one-parameter family of evaluations by a logarithm or an arctangent. Sun's series occur at three algebraic points of the curves; rational points give further series with integer parameters, for example
$\sum_{k\ge1}(73k^2+64k+16)\,T_{k-1}(8,-9)\,(9/50)^{k-1}\big/\big(k(2k+1)^2\binom{2k}{k}^2\big)=\tfrac{20}{3}\log 2$.
Every algebraic identity is reproduced by a program in exact arithmetic.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
For complex numbers $b,c$ the generalized central trinomial coefficient is
\begin{equation}\label{eq:T}
T_n(b,c)=[x^n](x^2+bx+c)^n=\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}\binom{2i}{i}\,b^{n-2i}c^{i},
\end{equation}
and $T_n=T_n(1,1)$ is the central trinomial coefficient. In 2019 Z.-W.~Sun found two rapidly convergent series for $\pi$ in which $T_{k-1}$ is divided by $k^2\binom{2k}{k}^2$ \cite[Conjecture~10.1]{Sun20}, and in 2021 five series of the same kind with the coefficients $T_k(8,-2)$, $T_k(2,-1)$ and $T_k(1,1)$ \cite[Conjecture~7.10]{Sun21}. All seven are evaluated here. The first theorem is Sun's Conjecture~10.1.

\begin{mainthm}\label{thm:A}
The following identities hold:
\begin{align}
S_1&:=\sum_{k=1}^{\infty}\frac{(105k-44)\,T_{k-1}}{k^2\bc{k}^{2}\,3^{k-1}}=\frac{5\pi}{\sqrt3}+6\log 3,\label{eq:S1}\\
S_2&:=\sum_{k=2}^{\infty}\frac{(5k-2)\,T_{k-1}}{(k-1)\,k^2\bc{k}^{2}\,3^{k-1}}=\frac{21-2\sqrt3\,\pi-9\log 3}{12}.\label{eq:S2}
\end{align}
\end{mainthm}

The second theorem contains the five identities of \cite[Conjecture~7.10]{Sun21}, in the order in which they are displayed there, with one value changed.

\begin{mainthm}\label{thm:B}
Put
\begin{align*}
P_3(k)&=32340k^2-28975k-63,\\
P_4(k)&=625k^3-2125k^2+1735k-249,\\
P_5(k)&=11979k^3-50303k^2+43769k-9725 .
\end{align*}
Then
\begin{align}
Q_1&:=\sum_{k=1}^{\infty}\frac{(33k^2+32k+8)\,T_{k-1}(8,-2)}{k(2k+1)^2\bc{k}^{2}\,18^{k-1}}=3\log 2,\label{eq:Q1}\\
Q_2&:=\sum_{k=1}^{\infty}\frac{(15k^3+8k^2-4k-2)\,T_{k-1}(2,-1)}{k^2(2k+1)^2\bc{k}^{2}}=\frac{\pi}{4\sqrt2},\label{eq:Q2}\\
Q_3&:=\sum_{k=0}^{\infty}\frac{P_3(k)\,T_k}{\bc{k}^{2}\,3^{k}}=1024+216\log 3-\frac{388}{9}\sqrt3\,\pi,\label{eq:Q3}\\
Q_4&:=\sum_{k=0}^{\infty}\frac{P_4(k)\,T_k(2,-1)}{\bc{k}^{2}}=-384-\frac{9\pi}{\sqrt2},\label{eq:Q4}\\
Q_5&:=\sum_{k=0}^{\infty}\frac{P_5(k)\,T_k(8,-2)}{\bc{k}^{2}\,18^{k}}=36\,(\log 2-288).\label{eq:Q5}
\end{align}
\end{mainthm}

The right-hand side printed in \cite[Conjecture~7.10]{Sun21} for the fourth sum is $9\pi/\sqrt2-384=-364.007\ldots$, whereas $Q_4=-403.9929\ldots$. The proof of \eqref{eq:Q4} yields the sign in $-384-36\,Q_2$; independently of that proof, Proposition~\ref{prop:sign} encloses $Q_4$ between $-404$ and $-403$ by rational arithmetic. The other six printed values are confirmed.

Both theorems are consequences of a statement about one function of two variables. Put
\begin{equation}\label{eq:cnpn}
c_n=\frac{16^n}{4\,(2n+1)^2\bc{n}^{2}},\qquad
p_n(s,t)=\sum_{j=0}^{n}\binom nj^{2}s^{j}t^{\,n-j},\qquad
U(s,t)=\sum_{n\ge0}c_n\,p_n(s,t).
\end{equation}
One has $p_n(s,t)=T_n(s+t,st)$ and $0<c_n\le\frac14$. The series converges absolutely on
\begin{equation}\label{eq:Omega}
\Omega=\bigl\{(s,t)\in\C^2:\ \sqrt{|s|}+\sqrt{|t|}<1\bigr\}
\end{equation}
and defines a holomorphic function there (Lemmas~\ref{lem:pn} and~\ref{lem:conv}). Two derivations act on it,
\begin{equation}\label{eq:DK}
D=s\,\partial_s+t\,\partial_t,\qquad K=s\,\partial_s-t\,\partial_t ,
\end{equation}
and explicitly $DU=\sum_{n\ge0}n\,c_np_n$ and $KU=(s-t)\sum_{n\ge1}n\,c_n\,p_{n-1}$.

\begin{mainthm}\label{thm:C}
In each of the following three cases the point $(s,t)$ lies in $\Omega$, and $U$, $DU$, $KU$ are evaluated at $(s,t)$.
\begin{enumerate}
\item[\textup{(I)}] Let $0\le r\le\frac35$ and
\[
s=\frac{r^2}{(1-r^2)(1+r^2)^2},\qquad t=-r^2s .
\]
Then
\begin{equation}\label{eq:CI}
\frac{r}{2(1+r^2)}\,\bigl(U+DU\bigr)+\frac{r}{2(1-r^2)}\,KU=\frac1{16}\log\frac{1+r}{1-r}.
\end{equation}
\item[\textup{(II)}] Let $0\le r\le\frac{21}{50}$, $d=r^2-2r-1$ and
\[
s=\frac{4r^3(1+r)^2}{(1+r^2)^2d^2},\qquad t=\frac{r^2(r^2-1)^3}{(1+r^2)^2d^2}.
\]
Then
\begin{equation}\label{eq:CII}
\begin{aligned}
\frac{r(r^2-1)(3r^2+2r+1)}{2(1+r^2)^2d}\,U
&-\frac{r(r+1)(r^4-10r^3+4r^2+6r+3)}{4(1+r^2)^2d}\,DU\\
&-\frac{r(r+1)}{4(1+r^2)}\,KU=\frac18\arctan r .
\end{aligned}
\end{equation}
\item[\textup{(III)}] Let $r\in\C$ with $|r-1|\le\frac38$, $h=r^2-3r+4$ and
\[
s=\frac{4(r-1)^3}{r(r+1)h^2},\qquad t=\frac{(r-1)^2}{h^2}.
\]
Then $r(r+1)h\ne0$ and
\begin{equation}\label{eq:CIII}
\begin{aligned}
-\frac{(r-1)(r^4-4r^3+5r^2-2r+4)}{2r(r+1)h^2}\,U
&-\frac{(r-1)(3r^4-15r^3+23r^2-19r+20)}{4r(r+1)h^2}\,DU\\
&+\frac{(r-1)(r^2-2r+3)}{4r(r+1)h}\,KU
=\frac1{32}\log\frac{r^2-3r+4}{r(r+1)},
\end{aligned}
\end{equation}
where the logarithm is the branch on the disc $|r-1|\le\frac38$ that is continuous and vanishes at $r=1$; for real $r$ it is the real logarithm.
\end{enumerate}
\end{mainthm}

The link with trinomial series is the following. Let $(b,c,z)$ be complex numbers and $\delta$ a square root of $b^2-4c$. At the point $s=(b+\delta)z/32$, $t=(b-\delta)z/32$ one has $c_np_n(s,t)=T_n(b,c)z^n/(4(2n+1)^2\binom{2n}{n}^2)$, so $U$, $DU$ and $KU$ become series of the kind occurring in Theorems~\ref{thm:A} and~\ref{thm:B} (Lemma~\ref{lem:ray}). The three curves pass through the points belonging to
\[
(b,c,z)=\bigl(8,-2,\tfrac1{18}\bigr),\qquad (2,-1,1),\qquad \bigl(1,1,\tfrac13\bigr)
\]
at $r=3-2\sqrt2$, $r=\sqrt2-1$ and $r=-\frac32+\sqrt5+\ii\bigl(\sqrt3-\frac{\sqrt{15}}2\bigr)$ respectively (Corollary~\ref{cor:points}). There \eqref{eq:CI} and \eqref{eq:CII} are the identities \eqref{eq:Q1} and \eqref{eq:Q2}, and the real and imaginary parts of \eqref{eq:CIII} give \eqref{eq:S1} and \eqref{eq:S2}. The three remaining identities of Theorem~\ref{thm:B} follow from these by the three-term recurrence of the trinomial coefficients. At other points the curves give series that are not in Sun's lists; four examples with integer parameters, such as
\begin{equation}\label{eq:example}
\sum_{k=1}^{\infty}\frac{(73k^2+64k+16)\,T_{k-1}(8,-9)}{k(2k+1)^2\bc{k}^{2}}\Bigl(\frac{9}{50}\Bigr)^{k-1}=\frac{20}{3}\log 2 ,
\end{equation}
are given in Corollary~\ref{cor:examples}.

\subsection{Earlier work}\label{ss:earlier}
The identities \eqref{eq:S1} and \eqref{eq:S2} were formulated by Sun on 7~December 2019 \cite[Conjecture~10.1 and Remark~10.1]{Sun20}; they were suggested by congruences modulo primes for the truncated sums \cite[Conjecture~10.2]{Sun20}, and \eqref{eq:S1} is quoted again in \cite[Section~1]{Sun22} as an example of an identity found in this way. At the end of \cite[Section~10]{Sun20} Sun reports that he was unable to find the exact values of the two series
\begin{equation}\label{eq:unknown}
\sum_{k=1}^{\infty}\frac{(8k-3)\,T_{k-1}(3,-4)}{k^2\bc{k}^{2}}\Bigl(-\frac{16}{25}\Bigr)^{k-1},\qquad
\sum_{k=1}^{\infty}\frac{(33k-14)\,T_{k-1}(8,-2)}{k^2\bc{k}^{2}\,18^{k-1}} ,
\end{equation}
whose weights are linear in $k$. The identity \eqref{eq:Q1} of \cite[Conjecture~7.10]{Sun21} uses the same coefficients $T_{k-1}(8,-2)/18^{k-1}$ as the second of them, with a weight that has the denominator $(2k+1)^2$; Remark~\ref{rem:unknown} explains where the two series \eqref{eq:unknown} stand with respect to Theorem~\ref{thm:C}. The background on $T_n(b,c)$ and on Sun's series for $1/\pi$ with trinomial coefficients is in \cite{Sun14}. The authors are not aware of a published proof of any of the seven identities, nor of a previous remark on the sign in \eqref{eq:Q4}; the comparison refers to version~8 of \cite{Sun21}, dated 2~June 2022, which is the latest version on arXiv at the time of writing.

\subsection{Method of proof}\label{ss:method}
The function $U$ satisfies two differential identities in the operators $D$ and $K$: one expresses $K^2U$ by $D^2U$ and $DKU$, the other expresses $(D+1)KU$ by $U$, $DU$, $D^2U$ and a constant (Lemma~\ref{lem:ids}). Hence, along any curve $r\mapsto(s(r),t(r))$ and for any coefficient functions $A,C,G$, the derivative of
\[
E=A\,U+C\,DU+G\,KU
\]
is a combination of $1$, $U$, $DU$, $KU$ and $D^2U$ with explicit coefficients (Proposition~\ref{prop:transport}). For the three curves of Theorem~\ref{thm:C} the four coefficients of $U$, $DU$, $KU$, $D^2U$ vanish identically and the remaining term is $1/(8(1-r^2))$, $1/(8(1+r^2))$ and $g'/(32g)$ with $g=h/(r(r+1))$ (Proposition~\ref{prop:curves}). Since $E$ vanishes at the initial point of each curve, integration gives Theorem~\ref{thm:C} once the curves are shown to stay in $\Omega$ (Lemma~\ref{lem:domain}). The passage from the three special points to the seven series uses only the three-term recurrence of $T_n(b,c)$, in the form of three rules for the moments $\sum_nP(n)\,T_n(b,c)z^n/(4(2n+1)^2\binom{2n}{n}^2)$ (Lemma~\ref{lem:moments}). Figure~\ref{fig:deps} shows the dependencies.

\begin{figure}[ht]
\centering
\includegraphics[width=0.94\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the results. An arrow from $X$ to $Y$ means that the proof of $Y$ uses $X$. Proposition~\ref{prop:sign} is independent of everything else and confirms the sign in \eqref{eq:Q4}.}
\label{fig:deps}
\end{figure}

The curves and coefficient functions are given in closed form, and the proof only uses that they satisfy the four equations of Proposition~\ref{prop:curves}; no classification of the rational solutions of these equations is attempted. For the first curve the verification is written out by hand. For the other two it is an expansion of rational functions, carried out by the program described in Section~\ref{s:code}.

\subsection{Conventions}\label{ss:conv}
The symbol $\bc{n}$ always denotes the central binomial coefficient. The letters $B$ and $L$ stand for $s+t$ and $s-t$. The imaginary unit is $\ii$, and $\jj=\ii\sqrt3$, so that $\jj^2=-3$. The logarithm of a positive number is real; complex logarithms are specified where they occur. An operator polynomial such as $(D+1)(2D+1)$ acts on $U$ before any multiplication by a function of $s,t$ written to its left. Empty sums are zero and $p_{-1}=0$.

\section{The series \texorpdfstring{$U$}{U}}\label{s:U}
This section collects the properties of the polynomials $p_n$ and of the function $U$ defined in \eqref{eq:cnpn}. Everything is derived from the binomial theorem; no result on special functions is quoted.

\subsection{The polynomials \texorpdfstring{$p_n$}{pn}}\label{ss:pn}
The polynomial $p_n(s,t)=\sum_j\binom nj^2s^jt^{n-j}$ is symmetric and homogeneous of degree $n$. Recall that $B=s+t$ and $L=s-t$, so that $B^2-4st=L^2$.

\begin{lemma}\label{lem:pn}
For all $n\ge0$ the following hold.
\begin{enumerate}
\item[\textup{(i)}] $p_n(s,t)=T_n(s+t,\,st)$.
\item[\textup{(ii)}] $\sum_{n\ge0}p_n(s,t)\,w^n=(1-2Bw+L^2w^2)^{-1/2}$ as formal power series in $w$.
\item[\textup{(iii)}] $(n+1)\,p_{n+1}=(2n+1)\,B\,p_n-n\,L^2\,p_{n-1}$.
\item[\textup{(iv)}] $Dp_n=n\,p_n$ and $Kp_n=n\,L\,p_{n-1}$.
\item[\textup{(v)}] $t\,(s\partial_s)^2p_n=s\,(t\partial_t)^2p_n$.
\item[\textup{(vi)}] $|p_n(s,t)|\le\bigl(\sqrt{|s|}+\sqrt{|t|}\bigr)^{2n}$ for all $s,t\in\C$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Since $(x+s)(x+t)=x^2+Bx+st$, the number $T_n(B,st)$ is the coefficient of $x^n$ in $(x+s)^n(x+t)^n$, which is $\sum_j\binom nj s^{j}\binom n{n-j}t^{\,n-j}=p_n(s,t)$.

(ii) The second expression in \eqref{eq:T} follows from the multinomial theorem: a monomial $x^n$ arises from $(x^2+bx+c)^n$ by choosing $x^2$ in $i$ factors, $c$ in $i$ factors and $bx$ in the remaining $n-2i$, in $n!/(i!\,i!\,(n-2i)!)=\binom n{2i}\binom{2i}i$ ways. Using $\sum_{n\ge 2i}\binom n{2i}b^{n-2i}w^n=w^{2i}(1-bw)^{-2i-1}$ and $\sum_{i\ge0}\binom{2i}iy^i=(1-4y)^{-1/2}$ one gets
\[
\sum_{n\ge0}T_n(b,c)\,w^n=\frac1{1-bw}\Bigl(1-\frac{4cw^2}{(1-bw)^2}\Bigr)^{-1/2}=\bigl(1-2bw+(b^2-4c)w^2\bigr)^{-1/2}.
\]
With $b=B$ and $c=st$ this is (ii), by (i).

(iii) The series $\Gamma(w)=(1-2Bw+L^2w^2)^{-1/2}$ satisfies $(1-2Bw+L^2w^2)\,\Gamma'(w)=(B-L^2w)\,\Gamma(w)$. The coefficient of $w^n$ gives $(n+1)p_{n+1}-2Bn\,p_n+L^2(n-1)p_{n-1}=B\,p_n-L^2p_{n-1}$.

(iv) The first statement is Euler's relation for a homogeneous polynomial. For the second, the coefficient of $s^jt^{n-j}$ in $Kp_n$ is $(2j-n)\binom nj^2$. In $n(s-t)\,p_{n-1}$ the same coefficient is $n\bigl(\binom{n-1}{j-1}^2-\binom{n-1}{j}^2\bigr)$, and since $\binom{n-1}{j-1}=\frac jn\binom nj$ and $\binom{n-1}{j}=\frac{n-j}n\binom nj$ this equals $\frac{j^2-(n-j)^2}{n}\binom nj^2=(2j-n)\binom nj^2$.

(v) The coefficient of $s^jt^{n-j+1}$ is $j^2\binom nj^2$ on the left and $(n-j+1)^2\binom n{j-1}^2$ on the right; they agree because $j\binom nj=(n-j+1)\binom n{j-1}$.

(vi) With $x=\sqrt{|s|}$ and $y=\sqrt{|t|}$, $|p_n(s,t)|\le\sum_j\bigl(\binom njx^{j}y^{\,n-j}\bigr)^2\le\bigl(\sum_j\binom njx^{j}y^{\,n-j}\bigr)^2=(x+y)^{2n}$.
\end{proof}

Part (iii) is the three-term recurrence of the trinomial coefficients, part (iv) describes the action of the two derivations \eqref{eq:DK}, and part (v) reflects the symmetry between the two factors $(x+s)^n$ and $(x+t)^n$. Together with the bound (vi) these are the only properties of the polynomials $p_n$ used in the sequel.

\subsection{Convergence}\label{ss:conv2}
The coefficients $c_n$ are bounded, so that $U$ converges wherever the polynomials $p_n$ decay geometrically.

\begin{lemma}\label{lem:conv}
\begin{enumerate}
\item[\textup{(i)}] $c_0=\frac14$ and $c_n=\dfrac{4n^2}{(2n+1)^2}\,c_{n-1}$ for $n\ge1$; in particular $0<c_n\le\frac14$ and $c_1=\frac19$.
\item[\textup{(ii)}] For every $\varrho<1$ the series $\sum_nc_np_n$ converges absolutely and uniformly on the set $\sqrt{|s|}+\sqrt{|t|}\le\varrho$. Consequently $U$ is holomorphic on $\Omega$, all its partial derivatives are obtained termwise, and for $(s,t)\in\Omega$ and $k\ge0$
\begin{equation}\label{eq:DkU}
D^kU=\sum_{n\ge0}n^k\,c_n\,p_n,\qquad KU=L\sum_{n\ge1}n\,c_n\,p_{n-1},
\end{equation}
with absolute convergence.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) From $\bc{n}=\frac{2(2n-1)}{n}\binom{2n-2}{n-1}$ one gets $c_n/c_{n-1}=16\,\frac{(2n-1)^2}{(2n+1)^2}\cdot\frac{n^2}{4(2n-1)^2}=\frac{4n^2}{(2n+1)^2}<1$.

(ii) By (i) and Lemma~\ref{lem:pn}(vi), $|c_np_n|\le\frac14\varrho^{2n}$ on that set, and the Weierstrass test applies. The set $\Omega$ is open and is the union of these sets, so $U$ is a locally uniform limit of polynomials; by Weierstrass's theorem it is holomorphic and may be differentiated termwise, with locally uniform convergence of the differentiated series. The formulas \eqref{eq:DkU} then follow from Lemma~\ref{lem:pn}(iv). The series are absolutely convergent because $n^k\varrho^{2n}$ is summable.
\end{proof}

All rearrangements of series in the sequel are rearrangements of absolutely convergent series of this kind and are not commented on further.

\subsection{Two differential identities}\label{ss:ids}
The operators $D$ and $K$ commute, since both are polynomials in the commuting operators $s\partial_s$ and $t\partial_t$. Moreover $DB=B$, $DL=L$, $KB=L$ and $KL=B$.

\begin{lemma}\label{lem:ids}
On $\Omega$ the function $U$ satisfies
\begin{align}
L\,(D^2+K^2)\,U&=2B\,DK\,U,\label{eq:id1}\\
L\,(D+1)K\,U&=\tfrac1{16}+B\,(D+1)(2D+1)\,U-\bigl(D+\tfrac12\bigr)^2U.\label{eq:id2}
\end{align}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pn}(v) and termwise differentiation, $t\,(s\partial_s)^2U=s\,(t\partial_t)^2U$. Since $s\partial_s=\frac12(D+K)$ and $t\partial_t=\frac12(D-K)$, this reads $t\,(D^2+2DK+K^2)U=s\,(D^2-2DK+K^2)U$, which is \eqref{eq:id1}.

For \eqref{eq:id2} compare homogeneous components. By \eqref{eq:DkU} the component of degree $n$ of $KU$ is $n\,c_n\,L\,p_{n-1}$, hence
\[
L\,(D+1)K\,U=L^2\sum_{n\ge1}n(n+1)\,c_n\,p_{n-1}.
\]
On the other hand, by Lemma~\ref{lem:conv}(i), $(n+\frac12)^2c_n=n^2c_{n-1}$ for $n\ge1$, so that
\[
\bigl(D+\tfrac12\bigr)^2U=\tfrac14c_0+\sum_{n\ge1}n^2\,c_{n-1}\,p_n
=\tfrac1{16}+\sum_{n\ge1}n\,c_{n-1}\bigl((2n-1)B\,p_{n-1}-(n-1)L^2p_{n-2}\bigr)
\]
by Lemma~\ref{lem:pn}(iii). The first part of the last sum is $B\sum_{m\ge0}(m+1)(2m+1)c_mp_m=B\,(D+1)(2D+1)U$, and the second part is $-L^2\sum_{m\ge1}(m+1)m\,c_m\,p_{m-1}=-L\,(D+1)KU$.
\end{proof}

Identity \eqref{eq:id1} holds for every series $\sum_n\gamma_np_n$; identity \eqref{eq:id2} uses the special coefficients $c_n$ through the relation $(n+\frac12)^2c_n=n^2c_{n-1}$, and the constant $\frac1{16}$, which comes from the term $n=0$, is the source of the elementary term in the transport formula below.

\section{Transport along a curve}\label{s:transport}
The two identities of Lemma~\ref{lem:ids} close the system formed by $U$, $DU$, $KU$ and $D^2U$ under differentiation along an arbitrary curve, up to an explicit elementary term.

\subsection{The transport formula}\label{ss:transport}
Let $J$ be an interval of the real line or a domain in $\C$, and let $s,t,A,C,G$ be functions on $J$ that are continuously differentiable in the first case and holomorphic in the second. A prime denotes the derivative with respect to the parameter $r\in J$.

\begin{proposition}\label{prop:transport}
Assume that $(s(r),t(r))\in\Omega$ and $s(r)\,t(r)\,L(r)\ne0$ for all $r\in J$. Put
\begin{equation}\label{eq:pqS}
p=\frac12\Bigl(\frac{s'}s+\frac{t'}t\Bigr),\qquad q=\frac12\Bigl(\frac{s'}s-\frac{t'}t\Bigr),\qquad S=C\,q+G\,p+\frac{2B\,G\,q}{L}.
\end{equation}
Then the function $E(r)=A\,U+C\,DU+G\,KU$, with $U,DU,KU$ evaluated at $(s(r),t(r))$, satisfies
\begin{equation}\label{eq:transport}
E'=\frac{S}{16L}+a_0\,U+a_1\,DU+a_2\,D^2U+a_3\,KU,
\end{equation}
where
\begin{equation}\label{eq:acoef}
\begin{aligned}
a_0&=A'+\bigl(B-\tfrac14\bigr)\frac SL,&\qquad a_1&=A\,p+C'+(3B-1)\frac SL,\\
a_2&=C\,p-G\,q+(2B-1)\frac SL,&\qquad a_3&=A\,q+G'-S .
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
For a holomorphic function $f$ on $\Omega$ the chain rule gives
\[
\frac{\dd}{\dd r}f(s,t)=s'\,\partial_sf+t'\,\partial_tf=\frac{s'}{s}\cdot\frac{(D+K)f}2+\frac{t'}{t}\cdot\frac{(D-K)f}2=p\,Df+q\,Kf .
\]
Applying this to $f=U$, $DU$, $KU$ and using that $D$ and $K$ commute,
\[
E'=A'U+A\,(p\,DU+q\,KU)+C'DU+C\,(p\,D^2U+q\,DKU)+G'KU+G\,(p\,DKU+q\,K^2U).
\]
By \eqref{eq:id1}, $K^2U=-D^2U+\frac{2B}{L}DKU$. Collecting terms,
\[
E'=A'U+(A\,p+C')\,DU+(C\,p-G\,q)\,D^2U+(A\,q+G')\,KU+S\cdot DKU .
\]
By \eqref{eq:id2}, expanded as $(D+1)(2D+1)=2D^2+3D+1$ and $(D+\frac12)^2=D^2+D+\frac14$,
\[
DKU=-KU+\frac1L\Bigl(\tfrac1{16}+\bigl(B-\tfrac14\bigr)U+(3B-1)\,DU+(2B-1)\,D^2U\Bigr).
\]
Substitution gives \eqref{eq:transport} with the coefficients \eqref{eq:acoef}.
\end{proof}

If the four coefficients $a_0,\dots,a_3$ vanish along the curve, then $E'=S/(16L)$ is a function of the parameter alone. The four equations $a_i=0$ form an underdetermined system of ordinary differential equations for the five functions $s,t,A,C,G$; the next subsection exhibits three rational solutions.

\subsection{Three curves}\label{ss:curves}
Table~\ref{tab:curves} lists three curves together with coefficient functions; they are the ones appearing in Theorem~\ref{thm:C}. Table~\ref{tab:aux} lists the auxiliary functions \eqref{eq:pqS} in factored form. Throughout, $d=r^2-2r-1$, $h=r^2-3r+4$ and $g=h/(r(r+1))$.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{2.1}
\begin{tabular}{@{}cll@{}}
\toprule
 & \multicolumn{1}{c}{$s$, $t$} & \multicolumn{1}{c}{$A$, $C$, $G$}\\
\midrule
I & $s=\dfrac{r^2}{(1-r^2)(1+r^2)^2}$,\quad $t=-r^2s$ & $A=C=\dfrac{r}{2(1+r^2)}$,\quad $G=\dfrac{r}{2(1-r^2)}$\\[2mm]
II & $s=\dfrac{4r^3(1+r)^2}{(1+r^2)^2d^2}$,\quad $t=\dfrac{r^2(r^2-1)^3}{(1+r^2)^2d^2}$ & $A=\dfrac{r(r^2-1)(3r^2+2r+1)}{2(1+r^2)^2d}$,\quad $G=-\dfrac{r(r+1)}{4(1+r^2)}$,\\
 & & $C=-\dfrac{r(r+1)(r^4-10r^3+4r^2+6r+3)}{4(1+r^2)^2d}$\\[2mm]
III & $s=\dfrac{4(r-1)^3}{r(r+1)h^2}$,\quad $t=\dfrac{(r-1)^2}{h^2}$ & $A=-\dfrac{(r-1)(r^4-4r^3+5r^2-2r+4)}{2r(r+1)h^2}$,\\
 & & $C=-\dfrac{(r-1)(3r^4-15r^3+23r^2-19r+20)}{4r(r+1)h^2}$,\\
 & & $G=\dfrac{(r-1)(r^2-2r+3)}{4r(r+1)h}$\\[1mm]
\bottomrule
\end{tabular}
\caption{The three curves and their coefficient functions; $d=r^2-2r-1$ and $h=r^2-3r+4$.}
\label{tab:curves}
\end{table}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{2.1}
\begin{tabular}{@{}cllll@{}}
\toprule
 & \multicolumn{1}{c}{$B$} & \multicolumn{1}{c}{$L$} & \multicolumn{1}{c}{$q$} & \multicolumn{1}{c}{$S/L$}\\
\midrule
I & $\dfrac{r^2}{(1+r^2)^2}$ & $\dfrac{r^2}{(1-r^2)(1+r^2)}$ & $-\dfrac1r$ & $\dfrac{2}{1-r^2}$\\
II & $\dfrac{r^2(r+1)^2(r^4-2r^3+6r-1)}{(1+r^2)^2d^2}$ & $-\dfrac{r^2(r+1)^2}{(1+r^2)\,d}$ & $-\dfrac{3r^2+2r+1}{2r(r^2-1)}$ & $\dfrac{2}{1+r^2}$\\
III & $\dfrac{(r-1)^2(r^2+5r-4)}{r(r+1)h^2}$ & $-\dfrac{(r-1)^2}{r(r+1)h}$ & $-\dfrac{d}{2r(r^2-1)}$ & $\dfrac{2d}{r(r+1)h}$\\[1mm]
\midrule
 & \multicolumn{4}{c}{$p$}\\
\midrule
I & \multicolumn{4}{l}{$\dfrac{3r^4-2r^2+3}{r(1-r^2)(1+r^2)}$}\\
II & \multicolumn{4}{l}{$-\dfrac{3r^6+4r^5-15r^4+32r^3+9r^2-4r-5}{2r(r^2-1)(1+r^2)\,d}$}\\
III & \multicolumn{4}{l}{$-\dfrac{d\,(5r^2+r+4)}{2r(r^2-1)\,h}$}\\[1mm]
\bottomrule
\end{tabular}
\caption{The functions $B=s+t$, $L=s-t$ and the functions \eqref{eq:pqS} for the three curves.}
\label{tab:aux}
\end{table}

\begin{proposition}\label{prop:curves}
For each of the three rows of Table~\ref{tab:curves} the following identities between rational functions of $r$ hold:
\begin{equation}\label{eq:four}
A'=\bigl(\tfrac14-B\bigr)\frac SL,\quad\ C'=(1-3B)\frac SL-A\,p,\quad\ G'=S-A\,q,\quad\ C\,p-G\,q=(1-2B)\frac SL ,
\end{equation}
that is, $a_0=a_1=a_2=a_3=0$ in \eqref{eq:acoef}. Moreover
\begin{equation}\label{eq:Eprime}
\frac{S}{16L}=\frac1{8(1-r^2)},\qquad \frac1{8(1+r^2)},\qquad \frac{d}{8\,r(r+1)h}=\frac{g'}{32\,g}
\end{equation}
for the rows \textup{I}, \textup{II}, \textup{III} respectively.
\end{proposition}
\begin{proof}
\emph{Row \textup{I}.} Logarithmic differentiation gives $s'/s=\frac2r+\frac{2r}{1-r^2}-\frac{4r}{1+r^2}$ and $t'/t=\frac2r+s'/s$, hence $q=-\frac1r$ and
\[
p=\frac3r+\frac{2r}{1-r^2}-\frac{4r}{1+r^2}=\frac{3r^4-2r^2+3}{r(1-r^2)(1+r^2)}.
\]
Further $B=s(1-r^2)$ and $L=s(1+r^2)$, so $B/L=(1-r^2)/(1+r^2)$, and
\begin{align*}
S&=-\frac{1}{2(1+r^2)}+\frac{3r^4-2r^2+3}{2(1-r^2)^2(1+r^2)}-\frac{1}{1+r^2}\\
&=\frac{3r^4-2r^2+3-3(1-r^2)^2}{2(1-r^2)^2(1+r^2)}=\frac{2r^2}{(1-r^2)^2(1+r^2)},
\end{align*}
which gives $S/L=2/(1-r^2)$. Now $A'=C'=\dfrac{1-r^2}{2(1+r^2)^2}$ and $G'=\dfrac{1+r^2}{2(1-r^2)^2}$, and the four identities \eqref{eq:four} read, after multiplication by the common denominators,
\begin{align*}
(1-r^2)^2&=(1+r^2)^2-4r^2,\\
(1-r^2)^2&=4(1+r^4-r^2)-(3r^4-2r^2+3),\\
(1+r^2)^2&=4r^2+(1-r^2)^2,\\
(3r^4-2r^2+3)+(1+r^2)^2&=4(1+r^4).
\end{align*}
Here the first line uses $\frac14-B=\frac{(1-r^2)^2}{4(1+r^2)^2}$, the second $1-3B=\frac{1+r^4-r^2}{(1+r^2)^2}$ and $A\,p=\frac{3r^4-2r^2+3}{2(1-r^2)(1+r^2)^2}$, the third $A\,q=-\frac1{2(1+r^2)}$, and the fourth $C\,p=A\,p$, $G\,q=-\frac1{2(1-r^2)}$ and $1-2B=\frac{1+r^4}{(1+r^2)^2}$. All four are evident.

\emph{Rows \textup{II} and \textup{III}.} The entries of Table~\ref{tab:aux} are obtained from Table~\ref{tab:curves} by the definitions \eqref{eq:pqS}. With these entries each of the four identities \eqref{eq:four} is an identity between rational functions whose denominators divide a power of $r(r^2-1)(1+r^2)\,d$ in row~II and of $r(r^2-1)\,h$ in row~III. They are verified by multiplying out; this is done by the program of Section~\ref{s:code}, which expands the four differences $a_0,\dots,a_3$ of \eqref{eq:acoef} and finds the zero rational function in each case.

The values of $S/(16L)$ are read off from the last column of Table~\ref{tab:aux}. Finally,
\[
\frac{g'}{g}=\frac{2r-3}{h}-\frac1r-\frac1{r+1}=\frac{(2r-3)(r^2+r)-(2r+1)(r^2-3r+4)}{r(r+1)h}=\frac{4(r^2-2r-1)}{r(r+1)h},
\]
which is the last equality in \eqref{eq:Eprime}.
\end{proof}

The polynomial $d=r^2-2r-1$ occurs in rows II and III in different roles: in row~II it is a denominator, in row~III it is the numerator of the derivative of $\log g$.

\section{Proof of Theorem~\ref{thm:C} and three special points}\label{s:proofC}
It remains to check that the three curves stay in the domain $\Omega$ and that the hypotheses of Proposition~\ref{prop:transport} hold away from the initial points; then the transport formula is integrated.

\subsection{The curves stay in \texorpdfstring{$\Omega$}{Omega}}\label{ss:domain}
The following bounds are far from sharp; they are chosen so that every step is a comparison of rational numbers.

\begin{lemma}\label{lem:domain}
\begin{enumerate}
\item[\textup{(I)}] For $0\le r\le\frac35$ on the curve \textup{I}: $\sqrt{|s|}+\sqrt{|t|}\le\frac{15}{17}$, and $s>0>t$ if $r>0$.
\item[\textup{(II)}] For $0\le r\le\frac{21}{50}$ on the curve \textup{II}: $d\le-1$, $\sqrt{|s|}+\sqrt{|t|}<1$, and $s>0>t$ if $r>0$.
\item[\textup{(III)}] For $|r-1|\le\frac38$ on the curve \textup{III}: $|r|\ge\frac58$, $|r+1|\ge\frac{13}8$, $|h|\ge\frac{95}{64}$, $\sqrt{|s|}+\sqrt{|t|}<\frac23$, and $s\,t\,L\ne0$ if $r\ne1$.
\end{enumerate}
In particular, in all three cases $(s,t)\in\Omega$, and $s\,t\,L\ne0$ except at the initial point $r=0$, respectively $r=1$, where $s=t=0$ and $A=C=G=0$.
\end{lemma}
\begin{proof}
(I) Here $s\ge0$, $t=-r^2s\le0$ and
\[
\sqrt{|s|}+\sqrt{|t|}=(1+r)\sqrt s=\frac{r}{1+r^2}\sqrt{\frac{1+r}{1-r}}\le\frac{3/5}{1+9/25}\cdot\sqrt{\frac{8/5}{2/5}}=\frac{15}{34}\cdot2=\frac{15}{17},
\]
because both factors increase on $[0,\frac35]$.

(II) For $0\le r\le2$ one has $-d=1+r(2-r)\ge1$. For $0<r<1$ the formulas of the curve give $s=4r^3(1+r)^2/\bigl((1+r^2)^2d^2\bigr)>0$ and $t=-r^2(1-r^2)^3/\bigl((1+r^2)^2d^2\bigr)<0$, so that $\sqrt{|s|}=2r^{3/2}(1+r)/\bigl((1+r^2)(-d)\bigr)$ and $\sqrt{|t|}=r(1-r^2)^{3/2}/\bigl((1+r^2)(-d)\bigr)$, and
\[
\sqrt{|s|}+\sqrt{|t|}=\frac{2r^{3/2}(1+r)+r(1-r^2)^{3/2}}{(1+r^2)(1+2r-r^2)}\le\frac{2r^{3/2}(1+r)+r}{1+2r-r^2}.
\]
The right-hand side is smaller than $1$ as soon as $2r^{3/2}(1+r)<1+r-r^2$. For $r\le\frac{21}{50}$ one has $\sqrt r\le\frac{13}{20}$, hence $2r^{3/2}(1+r)\le2\cdot\frac{21}{50}\cdot\frac{13}{20}\cdot\frac{71}{50}=\frac{38766}{50000}<1\le1+r(1-r)$.

(III) Write $r=1+\epsilon$ with $|\epsilon|\le\frac38$. Then $|r|\ge\frac58$, $|r+1|\ge\frac{13}8$ and $h=2-\epsilon+\epsilon^2$, so $|h|\ge2-\frac38-\frac9{64}=\frac{95}{64}$. Therefore
\[
\sqrt{|t|}=\frac{|\epsilon|}{|h|}\le\frac{24}{95}<\frac13,\qquad
|s|=\frac{4|\epsilon|^3}{|r|\,|r+1|\,|h|^2}\le\frac{4\cdot\frac{27}{512}}{\frac58\cdot\frac{13}8\cdot\frac{9025}{4096}}=\frac{55296}{586625}<\frac19 .
\]
For $r\ne1$ the numbers $s$ and $t$ are nonzero, and so is $L=-(r-1)^2/(r(r+1)h)$ (Table~\ref{tab:aux}).

At the initial points the factors $r$, respectively $r-1$, of $s,t,A,C,G$ vanish and the denominators do not.
\end{proof}

\subsection{Integration}\label{ss:integration}
With the lemma at hand the proof of Theorem~\ref{thm:C} is a matter of integrating \eqref{eq:Eprime}.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
The left-hand sides of \eqref{eq:CI}, \eqref{eq:CII} and \eqref{eq:CIII} are the functions $E=A\,U+C\,DU+G\,KU$ for the three rows of Table~\ref{tab:curves}.

\emph{Cases \textup{(I)} and \textup{(II)}.} Let $[0,r_0]$ be the interval of the statement. The functions $s,t,A,C,G$ are continuous on $[0,r_0]$, because their denominators do not vanish there, and $(s,t)\in\Omega$ by Lemma~\ref{lem:domain}; since $U$, $DU$, $KU$ are continuous on $\Omega$, the function $E$ is continuous on $[0,r_0]$, and $E(0)=0$. On $(0,r_0]$ the hypotheses of Proposition~\ref{prop:transport} hold by Lemma~\ref{lem:domain}, and Proposition~\ref{prop:curves} gives $E'(r)=1/(8(1-r^2))$, respectively $E'(r)=1/(8(1+r^2))$. Hence
\begin{align*}
E(r)&=\int_0^r\frac{\dd\rho}{8(1-\rho^2)}=\frac1{16}\log\frac{1+r}{1-r}&&\text{in case (I)},\\
E(r)&=\int_0^r\frac{\dd\rho}{8(1+\rho^2)}=\frac18\arctan r&&\text{in case (II)}.
\end{align*}

\emph{Case \textup{(III)}.} Let $\Delta$ be the closed disc $|r-1|\le\frac38$. By Lemma~\ref{lem:domain} the functions $s,t,A,C,G$ and $g=h/(r(r+1))$ are holomorphic in a neighbourhood of $\Delta$, the function $g$ has no zero there, and $g(1)=1$. Since a disc is simply connected, there is a unique holomorphic function $\ell$ near $\Delta$ with $\exp\ell=g$ and $\ell(1)=0$; it satisfies $\ell'=g'/g$, and it is real on $\Delta\cap\R$, where $g>0$. This is the logarithm in \eqref{eq:CIII}. The function $E$ is holomorphic in the interior of $\Delta$ and continuous on $\Delta$, and $E(1)=0$. On the punctured open disc the hypotheses of Proposition~\ref{prop:transport} hold with $J$ a domain in $\C$, and Proposition~\ref{prop:curves} gives $E'=g'/(32g)=\ell'/32$. Thus $E-\ell/32$ is constant on the punctured open disc, which is connected, and by continuity it vanishes on $\Delta$.
\end{proof}

The ranges of the parameter in Theorem~\ref{thm:C} are not optimal. The same proof applies on any interval or simply connected domain containing the initial point on which the curve stays in $\Omega$ and the denominators of Table~\ref{tab:curves} do not vanish; only the elementary bounds of Lemma~\ref{lem:domain} have to be replaced.

\subsection{Three special points}\label{ss:points}
The curves meet the points attached to Sun's series at the following parameters:
\begin{equation}\label{eq:rs}
r_{\mathrm I}=3-2\sqrt2,\qquad r_{\mathrm{II}}=\sqrt2-1,\qquad r_{\mathrm{III}}=-\tfrac32+\sqrt5+\ii\bigl(\sqrt3-\tfrac{\sqrt{15}}2\bigr).
\end{equation}
They lie in the ranges of Theorem~\ref{thm:C}: $r_{\mathrm I}<\frac15$; $r_{\mathrm{II}}<\frac{21}{50}$ because $\bigl(\frac{71}{50}\bigr)^2>2$; and $|r_{\mathrm{III}}-1|^2=\frac85\bigl(\frac52-\sqrt5\bigr)^2=18-8\sqrt5<\frac9{64}$ because $\sqrt5>\frac{1143}{512}$.

\begin{corollary}\label{cor:points}
At the parameters \eqref{eq:rs} the three curves pass through the points of Table~\ref{tab:points}, and Theorem~\ref{thm:C} gives
\begin{align}
\tfrac1{12}\,(U+DU)+\tfrac{\sqrt2}{16}\,KU&=\tfrac1{32}\log 2 &&\text{at }(s,t)=\Bigl(\tfrac{4+3\sqrt2}{288},\tfrac{4-3\sqrt2}{288}\Bigr),\label{eq:PI}\\
\tfrac{\sqrt2}{8}\,U+\tfrac{\sqrt2}{4}\,DU-\tfrac18\,KU&=\tfrac{\pi}{64} &&\text{at }(s,t)=\Bigl(\tfrac{1+\sqrt2}{16},\tfrac{1-\sqrt2}{16}\Bigr),\label{eq:PII}\\
\tfrac{13+7\jj}{192}\,U+\tfrac{20+13\jj}{192}\,DU-\tfrac{6+5\jj}{192}\,KU&=\tfrac{1}{64}\log 3+\tfrac{\ii\pi}{192} &&\text{at }(s,t)=\Bigl(\tfrac{1-\jj}{96},\tfrac{1+\jj}{96}\Bigr).\label{eq:PIII}
\end{align}
\end{corollary}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.55}
\begin{tabular}{@{}cccccccc@{}}
\toprule
 & $r$ & $B$ & $L$ & $A$ & $C$ & $G$ & $(b,c,z)$\\
\midrule
I & $3-2\sqrt2$ & $\frac1{36}$ & $\frac{\sqrt2}{48}$ & $\frac1{12}$ & $\frac1{12}$ & $\frac{\sqrt2}{16}$ & $(8,-2,\frac1{18})$\\
II & $\sqrt2-1$ & $\frac18$ & $\frac{\sqrt2}{8}$ & $\frac{\sqrt2}8$ & $\frac{\sqrt2}4$ & $-\frac18$ & $(2,-1,1)$\\
III & $r_{\mathrm{III}}$ & $\frac1{48}$ & $-\frac{\jj}{48}$ & $\frac{13+7\jj}{192}$ & $\frac{20+13\jj}{192}$ & $-\frac{6+5\jj}{192}$ & $(1,1,\frac13)$\\
\bottomrule
\end{tabular}
\caption{The three special points. The last column gives the triple $(b,c,z)$ with $B=bz/16$ and $L=\delta z/16$, where $\delta=6\sqrt2$, $2\sqrt2$, $-\jj$ is a square root of $b^2-4c$.}
\label{tab:points}
\end{table}

\begin{proof}
\emph{Point \textup{I}.} The number $r=r_{\mathrm I}=(\sqrt2-1)^2$ satisfies $1/r=3+2\sqrt2$, hence $1+r^2=6r$ and $1-r^2=4\sqrt2\,r$. Therefore
\[
s=\frac{r^2}{4\sqrt2\,r\cdot36r^2}=\frac{1}{144\sqrt2\,r}=\frac{4+3\sqrt2}{288},\qquad t=-r^2s=-\frac{r}{144\sqrt2}=\frac{4-3\sqrt2}{288},
\]
so $B=\frac1{36}$ and $L=\frac{\sqrt2}{48}$; further $A=C=\frac{r}{12r}=\frac1{12}$ and $G=\frac{r}{8\sqrt2\,r}=\frac{\sqrt2}{16}$. Finally $\bigl(\frac{1+r}{1-r}\bigr)^2=\frac{(1+r)^2}{(1-r)^2}=\frac{1+r^2+2r}{1+r^2-2r}=\frac{8r}{4r}=2$, so the right-hand side of \eqref{eq:CI} is $\frac1{32}\log2$.

\emph{Point \textup{II}.} The number $r=r_{\mathrm{II}}$ satisfies $1/r=\sqrt2+1$, hence $r^2=1-2r$, $1-r^2=2r$, $1+r^2=2\sqrt2\,r$, $1+r=\sqrt2$ and $d=-4r$. Therefore
\[
s=\frac{4r^3\cdot2}{8r^2\cdot16r^2}=\frac{1}{16\,r}=\frac{1+\sqrt2}{16},\qquad t=\frac{r^2\,(-2r)^3}{8r^2\cdot16r^2}=-\frac{r}{16}=\frac{1-\sqrt2}{16},
\]
so $B=\frac18$ and $L=\frac{\sqrt2}8$. Reducing with $r^2=1-2r$ gives $3r^2+2r+1=4(1-r)=4\sqrt2\,r$ and $r^4-10r^3+4r^2+6r+3=32(1-2r)=32r^2$, whence
\[
A=\frac{r\,(-2r)\,4\sqrt2\,r}{2\cdot8r^2\cdot(-4r)}=\frac{\sqrt2}8,\qquad
C=-\frac{r\,\sqrt2\cdot32r^2}{4\cdot8r^2\cdot(-4r)}=\frac{\sqrt2}4,\qquad
G=-\frac{r\sqrt2}{4\cdot2\sqrt2\,r}=-\frac18 .
\]
Since $\tan\frac\pi8=\sqrt2-1$, the right-hand side of \eqref{eq:CII} is $\frac{\pi}{64}$.

\emph{Point \textup{III}.} Let $\zeta=\frac{-1+\jj}2$, so that $\zeta^2+\zeta+1=0$. The number $r=r_{\mathrm{III}}$ is a root of $x^2+(1-4\zeta)x+4\zeta$: the discriminant of this polynomial is $(1-4\zeta)^2-16\zeta=5-20\,\jj=(2\sqrt5-\ii\sqrt{15})^2$, and $\frac12\bigl(-1+4\zeta+2\sqrt5-\ii\sqrt{15}\bigr)=r_{\mathrm{III}}$. In other words,
\begin{equation}\label{eq:rIIIrel}
r(r+1)=4\zeta\,(r-1),\qquad\text{hence}\qquad h=r(r+1)-4(r-1)=4(\zeta-1)(r-1).
\end{equation}
Using $(\zeta-1)^2=-3\zeta$ and $\zeta^{-1}=\zeta^2=-1-\zeta$ one finds
\[
t=\frac{(r-1)^2}{h^2}=\frac{1}{16(\zeta-1)^2}=-\frac{\zeta^2}{48}=\frac{1+\jj}{96},\qquad
s=t\cdot\frac{4(r-1)}{r(r+1)}=\frac t\zeta=-\frac{\zeta}{48}=\frac{1-\jj}{96},
\]
so $B=\frac1{48}$ and $L=-\frac{\jj}{48}$, and $g=h/(r(r+1))=(\zeta-1)/\zeta=2+\zeta=\frac{3+\jj}2$. By \eqref{eq:rIIIrel}, $r^2-2r+3=(4\zeta-3)(r-1)$ and $r(r+1)h=16\zeta(\zeta-1)(r-1)^2=-16\,\jj\,(r-1)^2$, so
\[
G=\frac{(4\zeta-3)(r-1)^2}{-64\,\jj\,(r-1)^2}=\frac{5-2\jj}{64\,\jj}=-\frac{6+5\jj}{192}.
\]
For $A$ and $C$ note that $r(r+1)h^2=64\zeta(\zeta-1)^2(r-1)^3=-192\,\zeta^2(r-1)^3$, and that division with remainder by $x^2+(1-4\zeta)x+4\zeta$ shows
\[
r^4-4r^3+5r^2-2r+4=(8-20\,\jj)(r-1)^2,\qquad 3r^4-15r^3+23r^2-19r+20=(38-66\,\jj)(r-1)^2
\]
at $r=r_{\mathrm{III}}$. Since $\zeta^{-2}=\zeta$, the formulas of Table~\ref{tab:curves} give $A=\frac{(8-20\jj)\zeta}{384}=\frac{13+7\jj}{192}$ and $C=\frac{(38-66\jj)\zeta}{768}=\frac{20+13\jj}{192}$.

It remains to identify $\ell(r_{\mathrm{III}})$. Since $\exp\ell(r_{\mathrm{III}})=\frac{3+\jj}2=\sqrt3\,e^{\ii\pi/6}$, one has $\ell(r_{\mathrm{III}})=\frac12\log3+\ii\bigl(\frac\pi6+2\pi m\bigr)$ for some integer $m$. On the disc $\Delta$, by Lemma~\ref{lem:domain} and $|d|=|(r-1)^2-2|\le\frac{137}{64}$,
\[
\Bigl|\frac{g'}{g}\Bigr|=\frac{4|d|}{|r|\,|r+1|\,|h|}\le\frac{4\cdot\frac{137}{64}}{\frac58\cdot\frac{13}{8}\cdot\frac{95}{64}}=\frac{35072}{6175}<6,
\]
so integrating $\ell'=g'/g$ along the segment from $1$ to $r_{\mathrm{III}}$, of length less than $\frac38$, gives $|\ell(r_{\mathrm{III}})|<\frac94<\pi$. Thus $m=0$, and the right-hand side of \eqref{eq:CIII} is $\frac1{64}\log3+\frac{\ii\pi}{192}$.

The last column of Table~\ref{tab:points} follows from $B=bz/16$ and $L^2=(b^2-4c)z^2/256$.
\end{proof}

The relations \eqref{eq:PI} and \eqref{eq:PII} are real. In \eqref{eq:PIII} the numbers $U$ and $DU$ are real and $KU$ is $\jj$ times a real number (Lemma~\ref{lem:ray}), so that \eqref{eq:PIII} consists of two real relations; this is why the third curve yields two of Sun's identities.

\section{Rays and moments}\label{s:moments}
Theorem~\ref{thm:C} is a statement about the function $U$ of two variables. On a ray through the origin of the $(s,t)$-plane the function $U$ becomes a power series in one variable with trinomial coefficients, and the three-term recurrence of these coefficients produces linear relations between the sums $\sum_nP(n)\,u_n$ with polynomial weights $P$. These relations are what turns the three identities of Corollary~\ref{cor:points} into the seven identities of Theorems~\ref{thm:A} and~\ref{thm:B}.

\subsection{Restriction to a ray}\label{ss:ray}
Fix complex numbers $b,c,z$ and a square root $\delta$ of $b^2-4c$, and put
\begin{equation}\label{eq:ray}
s=\frac{(b+\delta)\,z}{32},\qquad t=\frac{(b-\delta)\,z}{32},\qquad u_n=\frac{T_n(b,c)\,z^n}{4\,(2n+1)^2\bc{n}^{2}}\quad(n\ge0),\qquad u_{-1}=0 .
\end{equation}

\begin{lemma}\label{lem:ray}
Assume that the point $(s,t)$ of \eqref{eq:ray} lies in $\Omega$. Then:
\begin{enumerate}
\item[\textup{(i)}] $B=\dfrac{bz}{16}$, $L=\dfrac{\delta z}{16}$, $c_n\,p_n(s,t)=u_n$, and $D^kU=\sum_{n\ge0}n^k\,u_n$ for $k\ge0$;
\item[\textup{(ii)}] $\dfrac{T_{k-1}(b,c)\,z^{k-1}}{k^2\bc{k}^{2}}=u_{k-1}$ and $\dfrac{T_{k}(b,c)\,z^{k}}{\bc{k}^{2}}=4(2k+1)^2\,u_k$;
\item[\textup{(iii)}] $KU=4L\displaystyle\sum_{k\ge1}\frac{k^3}{(2k+1)^2}\,u_{k-1}$;
\item[\textup{(iv)}] $u_0=\frac14$, $u_1=\frac B9$, and for all $n\ge1$
\begin{equation}\label{eq:urec}
(2n+1)^2(2n-1)^2\,u_n=4B\,n\,(2n-1)^3\,u_{n-1}-16L^2\,n\,(n-1)^3\,u_{n-2}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Clearly $s+t=bz/16$, $s-t=\delta z/16$ and $st=(b^2-\delta^2)z^2/1024=cz^2/256$. By \eqref{eq:T}, $T_n(\lambda b,\lambda^2c)=\lambda^nT_n(b,c)$, so Lemma~\ref{lem:pn}(i) gives $p_n(s,t)=T_n\bigl(\frac{bz}{16},\frac{cz^2}{256}\bigr)=(z/16)^nT_n(b,c)$ and $c_np_n(s,t)=u_n$. The formula for $D^kU$ is \eqref{eq:DkU}.

(ii) This is $k\bc{k}=2(2k-1)\binom{2k-2}{k-1}$, and the definition of $u_k$.

(iii) By \eqref{eq:DkU} and Lemma~\ref{lem:conv}(i), $KU=L\sum_{n\ge1}n\,c_n\,p_{n-1}=L\sum_{n\ge1}\frac{4n^3}{(2n+1)^2}\,c_{n-1}p_{n-1}$.

(iv) The values of $u_0$ and $u_1$ follow from $c_0=\frac14$, $c_1=\frac19$, $p_0=1$, $p_1=B$. Multiply the recurrence $n\,p_n=(2n-1)B\,p_{n-1}-(n-1)L^2p_{n-2}$ of Lemma~\ref{lem:pn}(iii) by $c_n$ and use $c_n=\frac{4n^2}{(2n+1)^2}c_{n-1}=\frac{16n^2(n-1)^2}{(2n+1)^2(2n-1)^2}c_{n-2}$:
\[
n\,u_n=\frac{4n^2(2n-1)}{(2n+1)^2}\,B\,u_{n-1}-\frac{16n^2(n-1)^3}{(2n+1)^2(2n-1)^2}\,L^2\,u_{n-2}.
\]
Multiplication by $(2n+1)^2(2n-1)^2/n$ gives \eqref{eq:urec}.
\end{proof}

In the situation of the lemma, $|u_n|\le\frac14\varrho^{2n}$ with $\varrho=\sqrt{|s|}+\sqrt{|t|}<1$, so that for every polynomial $P$ the \emph{moment}
\begin{equation}\label{eq:moment}
\Mo(P)=\sum_{n\ge0}P(n)\,u_n
\end{equation}
converges absolutely. By part (i), $\Mo(P)=P(D)\,U$.

\subsection{Three rules}\label{ss:rules}
The recurrence \eqref{eq:urec} is used in three ways: multiplied by a polynomial, divided by $n$, and shifted by two.

\begin{lemma}\label{lem:moments}
In the situation of Lemma~\ref{lem:ray} the following hold.
\begin{enumerate}
\item[\textup{(a)}] For every polynomial $\phi$,
\begin{equation}\label{eq:ruleA}
\begin{gathered}
\Mo(\Lambda\phi)=\frac{\phi(0)}{4},\qquad\text{where}\\
(\Lambda\phi)(n)=\phi(n)\,(4n^2-1)^2-4B\,\phi(n+1)\,(n+1)(2n+1)^3+16L^2\,\phi(n+2)\,(n+1)^3(n+2).
\end{gathered}
\end{equation}
\item[\textup{(b)}] $\displaystyle\sum_{n\ge1}\frac{u_n}{n}=\Mo(\nu)$, where $\nu(n)=-16n^3+8n+4B\,(2n+1)^3-16L^2\,(n+1)^3$.
\item[\textup{(c)}] If $L\ne0$, then
\begin{equation}\label{eq:ruleC}
\begin{gathered}
\sum_{k\ge1}\frac{k^3}{(2k+1)^2}\,u_{k-1}=\frac1{16L^2}+\Mo(\kappa),\qquad\text{where}\\
\kappa(n)=(n+1)^3+\frac{(n-1)\bigl(n+\frac12\bigr)^2-B\,n(n+1)(2n+1)}{L^2}.
\end{gathered}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Multiply \eqref{eq:urec} by $\phi(n)$ and sum over $n\ge1$. Shifting the index by one and by two on the right,
\begin{align*}
\sum_{n\ge1}\phi(n)(4n^2-1)^2u_n={}&4B\sum_{m\ge0}\phi(m+1)(m+1)(2m+1)^3u_m\\
&-16L^2\sum_{m\ge0}\phi(m+2)(m+2)(m+1)^3u_m .
\end{align*}
Adding the term $\phi(0)\,u_0=\phi(0)/4$ for $n=0$ on the left gives \eqref{eq:ruleA}.

(b) Divide \eqref{eq:urec} by $n$ and sum over $n\ge1$. Since $(4n^2-1)^2/n=16n^3-8n+1/n$, and since $16n^3-8n$ vanishes at $n=0$,
\[
\Mo(16n^3-8n)+\sum_{n\ge1}\frac{u_n}{n}=4B\,\Mo\bigl((2n+1)^3\bigr)-16L^2\,\Mo\bigl((n+1)^3\bigr).
\]

(c) Put $w_n=\frac{(n+1)^3}{(2n+3)^2}\,u_n$, so that the sum in \eqref{eq:ruleC} is $\sum_{n\ge0}w_n$. Replace $n$ by $n+2$ in \eqref{eq:urec} and divide by $(n+2)(2n+3)^2$:
\[
16L^2\,w_n=4B\,(2n+3)\,u_{n+1}-\frac{(2n+5)^2}{n+2}\,u_{n+2}\qquad(n\ge0).
\]
Summing over $n\ge0$ and using $(2m+1)^2/m=4m+4+1/m$,
\[
16L^2\sum_{n\ge0}w_n=4B\sum_{m\ge1}(2m+1)\,u_m-\sum_{m\ge2}(4m+4)\,u_m-\sum_{m\ge2}\frac{u_m}{m}.
\]
The three sums on the right are $\Mo(2n+1)-u_0$, $\Mo(4n+4)-4u_0-8u_1$ and, by (b), $\Mo(\nu)-u_1$. With $u_0=\frac14$ and $u_1=\frac B9$ the constants add up to $-B+1+\frac89B+\frac19B=1$, so
\[
16L^2\sum_{n\ge0}w_n=1+\Mo\bigl(4B(2n+1)-4n-4-\nu(n)\bigr).
\]
Finally $4B(2n+1)-4n-4-\nu(n)=16(n-1)\bigl(n+\frac12\bigr)^2-16B\,n(n+1)(2n+1)+16L^2(n+1)^3$, because $16n^3-12n-4=16(n-1)(n+\frac12)^2$ and $(2n+1)-(2n+1)^3=-4n(n+1)(2n+1)$. Division by $16L^2$ gives \eqref{eq:ruleC}.
\end{proof}

Rule (a) with $\phi=1$ is the inhomogeneous differential equation of order four satisfied by $U$ along the ray: in terms of $z$ and $\theta=z\,\dd/\dd z$ it reads
\[
\bigl\{16(4\theta^2-1)^2-4bz\,(\theta+1)(2\theta+1)^3+(b^2-4c)\,z^2\,(\theta+1)^3(\theta+2)\bigr\}\,U=4 .
\]
The leading coefficient of $\Lambda\phi$ is $16(1-2B+L^2)$ times that of $\phi$. When this number is not zero, rule (a) reduces every moment to a combination of $\Mo(1)$, $\Mo(n)$, $\Mo(n^2)$, $\Mo(n^3)$ and a constant; rules (b) and (c) do the same for the two sums with denominators that occur in Sun's series. By Lemma~\ref{lem:ray}(iii), rule (c) is a formula for $KU/(4L)$.

\subsection{The three special points}\label{ss:data}
At the points of Table~\ref{tab:points} the hypotheses of Lemma~\ref{lem:ray} hold with the triples $(b,c,z)$ and the roots $\delta$ listed there, since the points lie in $\Omega$ by Theorem~\ref{thm:C}. Table~\ref{tab:moments} lists the coefficients $4B$ and $16L^2$ of the operator $\Lambda$ and of the polynomial $\nu$, the constant $1/(16L^2)$ and the polynomial $\kappa$ at each of them. A subscript $\mathrm I$, $\mathrm{II}$ or $\mathrm{III}$ on $\Mo$, $\Lambda$, $\kappa$, $\nu$ refers to the point.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{@{}cccccl@{}}
\toprule
 & $(b,c,z)$ & $4B$ & $16L^2$ & $\dfrac1{16L^2}$ & \multicolumn{1}{c}{$\kappa(n)$}\\
\midrule
I & $(8,-2,\frac1{18})$ & $\frac19$ & $\frac1{72}$ & $72$ & $1089n^3-93n^2-893n-287$\\
II & $(2,-1,1)$ & $\frac12$ & $\frac12$ & $2$ & $25n^3-9n^2-25n-7$\\
III & $(1,1,\frac13)$ & $\frac1{12}$ & $-\frac1{48}$ & $-48$ & $-735n^3+51n^2+595n+193$\\
\bottomrule
\end{tabular}
\caption{The data of Lemma~\ref{lem:moments} at the three special points.}
\label{tab:moments}
\end{table}

For instance, at the first point $\kappa(n)=(n+1)^3+1152\,(n-1)(n+\frac12)^2-32\,n(n+1)(2n+1)$ and
\[
(\Lambda_{\mathrm I}\phi)(n)=\phi(n)\,(4n^2-1)^2-\tfrac19\,\phi(n+1)\,(n+1)(2n+1)^3+\tfrac1{72}\,\phi(n+2)\,(n+1)^3(n+2);
\]
at the second and at the third point the same formulas of Lemma~\ref{lem:moments}, with $(4B,16L^2)=(\frac12,\frac12)$ and $(\frac1{12},-\frac1{48})$, give
\begin{align*}
\kappa_{\mathrm{II}}(n)&=(n+1)^3+32\,(n-1)(n+\tfrac12)^2-4\,n(n+1)(2n+1)\\
&=25n^3-9n^2-25n-7,\\
\kappa_{\mathrm{III}}(n)&=(n+1)^3-768\,(n-1)(n+\tfrac12)^2+16\,n(n+1)(2n+1)\\
&=-735n^3+51n^2+595n+193,
\end{align*}
since $32\,(n-1)(n+\frac12)^2=32n^3-24n-8$ and $4n(n+1)(2n+1)=8n^3+12n^2+4n$, and
\begin{align*}
(\Lambda_{\mathrm{II}}\phi)(n)&=\phi(n)\,(4n^2-1)^2-\tfrac12\,\phi(n+1)\,(n+1)(2n+1)^3\\
&\qquad+\tfrac12\,\phi(n+2)\,(n+1)^3(n+2),\\
(\Lambda_{\mathrm{III}}\phi)(n)&=\phi(n)\,(4n^2-1)^2-\tfrac1{12}\,\phi(n+1)\,(n+1)(2n+1)^3\\
&\qquad-\tfrac1{48}\,\phi(n+2)\,(n+1)^3(n+2).
\end{align*}

\section{Proof of Theorem~\ref{thm:A}}\label{s:proofA}
Both series of Theorem~\ref{thm:A} live at the third special point, where $(b,c,z)=(1,1,\frac13)$ and $\delta=-\jj$. The numbers $u_n=T_n\,3^{-n}/(4(2n+1)^2\binom{2n}{n}^2)$ are real, hence so are all moments.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Lemma~\ref{lem:ray}(ii),
\begin{equation}\label{eq:S1mom}
S_1=\sum_{k\ge1}(105k-44)\,u_{k-1}=\Mo_{\mathrm{III}}(\sigma_1),\qquad \sigma_1(n)=105n+61 .
\end{equation}
Similarly $S_2=\sum_{k\ge2}\frac{5k-2}{k-1}\,u_{k-1}=\sum_{n\ge1}\bigl(5+\frac3n\bigr)u_n$. By Lemma~\ref{lem:moments}(b) with $4B=\frac1{12}$ and $16L^2=-\frac1{48}$,
\[
\nu_{\mathrm{III}}(n)=-16n^3+8n+\tfrac1{12}(2n+1)^3+\tfrac1{48}(n+1)^3=\tfrac1{48}\bigl(-735n^3+51n^2+411n+5\bigr),
\]
and therefore
\begin{equation}\label{eq:S2mom}
S_2=\Mo_{\mathrm{III}}(\sigma_2)-\tfrac54,\qquad \sigma_2(n)=5+3\nu_{\mathrm{III}}(n)=\tfrac1{16}\bigl(-735n^3+51n^2+411n+85\bigr).
\end{equation}
By Lemma~\ref{lem:ray}(iii), Lemma~\ref{lem:moments}(c) and Table~\ref{tab:moments}, $KU=4L\,(\Mo_{\mathrm{III}}(\kappa_{\mathrm{III}})-48)$ with $4L=-\frac{\jj}{12}$. Multiply \eqref{eq:PIII} by $192$ and insert this; since $-(6+5\jj)\cdot\bigl(-\frac{\jj}{12}\bigr)=\frac{-5+2\jj}{4}$, the result is
\begin{equation}\label{eq:PIIImom}
\Mo_{\mathrm{III}}\Bigl(13+20n-\tfrac54\,\kappa_{\mathrm{III}}(n)\Bigr)+60+\jj\,\Bigl\{\Mo_{\mathrm{III}}\Bigl(7+13n+\tfrac12\,\kappa_{\mathrm{III}}(n)\Bigr)-24\Bigr\}=3\log3+\ii\pi .
\end{equation}
The two polynomials are
\begin{align*}
13+20n-\tfrac54\,\kappa_{\mathrm{III}}(n)&=\tfrac14\bigl(3675n^3-255n^2-2895n-913\bigr)=-2\,\sigma_1(n)-20\,\sigma_2(n),\\
7+13n+\tfrac12\,\kappa_{\mathrm{III}}(n)&=\tfrac12\bigl(-735n^3+51n^2+621n+207\bigr)=\sigma_1(n)+8\,\sigma_2(n).
\end{align*}
All moments being real, the real part of \eqref{eq:PIIImom} and its imaginary part divided by $\sqrt3$ are, by \eqref{eq:S1mom} and \eqref{eq:S2mom},
\[
-2S_1-20\bigl(S_2+\tfrac54\bigr)+60=3\log 3,\qquad S_1+8\bigl(S_2+\tfrac54\bigr)-24=\frac{\pi}{\sqrt3},
\]
that is,
\begin{equation}\label{eq:S12sys}
S_1+10\,S_2=\frac{35}{2}-\frac32\log3,\qquad S_1+8\,S_2=14+\frac{\pi}{\sqrt3}.
\end{equation}
Subtracting, $2S_2=\frac72-\frac32\log3-\frac{\pi}{\sqrt3}$, which is \eqref{eq:S2}; then $S_1=14+\frac{\pi}{\sqrt3}-8S_2=6\log3+\frac{5\pi}{\sqrt3}$, which is \eqref{eq:S1}.
\end{proof}

The system \eqref{eq:S12sys} shows that the two natural combinations are $S_1+10S_2$, which involves only $\log3$, and $S_1+8S_2$, which involves only $\pi/\sqrt3$.

\section{Proof of Theorem~\ref{thm:B}}\label{s:proofB}
The first two identities are the relations \eqref{eq:PI} and \eqref{eq:PII} rewritten; the last three are reduced to them, and to Theorem~\ref{thm:A}, by rule (a) of Lemma~\ref{lem:moments}.

\begin{proof}[Proof of \eqref{eq:Q1} and \eqref{eq:Q2}]
At the first point, $(b,c,z)=(8,-2,\frac1{18})$ and $\frac1{4L}=6\sqrt2$. By Lemma~\ref{lem:ray}(ii) and the identity $k(33k^2+32k+8)=8k(2k+1)^2+k^3$,
\begin{align*}
Q_1&=\sum_{k\ge1}\frac{k(33k^2+32k+8)}{(2k+1)^2}\,u_{k-1}=8\sum_{k\ge1}k\,u_{k-1}+\sum_{k\ge1}\frac{k^3}{(2k+1)^2}\,u_{k-1}\\
&=8\,(U+DU)+6\sqrt2\,KU,
\end{align*}
by Lemma~\ref{lem:ray}(i),(iii). This is $96$ times the left-hand side of \eqref{eq:PI}, so $Q_1=3\log2$.

At the second point, $(b,c,z)=(2,-1,1)$ and $\frac1{4L}=\sqrt2$. Since $15k^3+8k^2-4k-2=(4k-2)(2k+1)^2-k^3$,
\[
Q_2=\sum_{k\ge1}(4k-2)\,u_{k-1}-\sum_{k\ge1}\frac{k^3}{(2k+1)^2}\,u_{k-1}=2U+4\,DU-\sqrt2\,KU,
\]
which is $8\sqrt2$ times the left-hand side of \eqref{eq:PII}, so $Q_2=\frac{8\sqrt2\,\pi}{64}=\frac{\pi}{4\sqrt2}$.
\end{proof}

For the remaining identities it is convenient to record $Q_1$ and $Q_2$ as moments. By Lemma~\ref{lem:moments}(c) and Table~\ref{tab:moments},
\begin{equation}\label{eq:Q12mom}
\begin{aligned}
Q_1&=\Mo_{\mathrm I}(\omega_1)+72,&\qquad \omega_1(n)&=8(n+1)+\kappa_{\mathrm I}(n)=1089n^3-93n^2-885n-279,\\
Q_2&=\Mo_{\mathrm{II}}(\omega_2)-2,&\qquad \omega_2(n)&=4n+2-\kappa_{\mathrm{II}}(n)=-25n^3+9n^2+29n+9 .
\end{aligned}
\end{equation}

\begin{proof}[Proof of \eqref{eq:Q3}, \eqref{eq:Q4} and \eqref{eq:Q5}]
By Lemma~\ref{lem:ray}(ii), $Q_i=\Mo\bigl(4(2n+1)^2P_i(n)\bigr)$ for $i=3,4,5$, the moment being taken at the third, second and first point respectively. The three weights are
\begin{align*}
4(2n+1)^2P_3(n)&=517440n^4+53840n^3-335248n^2-116908n-252,\\
4(2n+1)^2P_4(n)&=10000n^5-24000n^4-3740n^3+15276n^2+2956n-996,\\
4(2n+1)^2P_5(n)&=191664n^5-613184n^4-56628n^3+343492n^2+19476n-38900 .
\end{align*}
On the other hand, by \eqref{eq:ruleA} and Table~\ref{tab:moments},
\begin{align*}
(\Lambda_{\mathrm{III}}1)(n)&=\tfrac{245}{16}n^4-\tfrac{85}{48}n^3-\tfrac{155}{16}n^2-\tfrac{35}{48}n+\tfrac78,\\
\bigl(\Lambda_{\mathrm{II}}(800n-1248)\bigr)(n)&=10000n^5-24000n^4-4640n^3+15600n^2+4000n-672,\\
\bigl(\Lambda_{\mathrm{I}}(12672(n-3))\bigr)(n)&=191664n^5-613184n^4-69696n^3+344608n^2+30096n-35552 .
\end{align*}
Comparing coefficients, with $\sigma_1,\sigma_2$ from \eqref{eq:S1mom}, \eqref{eq:S2mom} and $\omega_1,\omega_2$ from \eqref{eq:Q12mom}, one finds the polynomial identities
\begin{align}
4(2n+1)^2P_3(n)&=33792\,(\Lambda_{\mathrm{III}}1)(n)-\tfrac{820}{3}\,\sigma_1(n)-\tfrac{7424}{3}\,\sigma_2(n),\label{eq:P3id}\\
4(2n+1)^2P_4(n)&=\bigl(\Lambda_{\mathrm{II}}(800n-1248)\bigr)(n)-36\,\omega_2(n),\label{eq:P4id}\\
4(2n+1)^2P_5(n)&=\bigl(\Lambda_{\mathrm{I}}(12672(n-3))\bigr)(n)+12\,\omega_1(n).\label{eq:P5id}
\end{align}
For instance, the difference of the two sides of \eqref{eq:P4id} without the last term is $900n^3-324n^2-1044n-324=-36\,\omega_2(n)$, and in \eqref{eq:P5id} it is $13068n^3-1116n^2-10620n-3348=12\,\omega_1(n)$. Apply the moment functional and rule (a) of Lemma~\ref{lem:moments}, which gives $\Mo(\Lambda\phi)=\phi(0)/4$, that is $8448$, $-312$ and $-9504$ in the three cases. With \eqref{eq:S1mom}, \eqref{eq:S2mom} and \eqref{eq:Q12mom},
\begin{align*}
Q_3&=8448-\tfrac{820}{3}\,S_1-\tfrac{7424}{3}\bigl(S_2+\tfrac54\bigr)=\frac{16064-820\,S_1-7424\,S_2}{3},\\
Q_4&=-312-36\,(Q_2+2)=-384-36\,Q_2,\\
Q_5&=-9504+12\,(Q_1-72)=12\,Q_1-10368 .
\end{align*}
Inserting $Q_1=3\log2$ and $Q_2=\pi/(4\sqrt2)$ gives \eqref{eq:Q5} and \eqref{eq:Q4}. Inserting Theorem~\ref{thm:A},
\begin{align*}
820\,S_1+7424\,S_2&=12992+\Bigl(\frac{4100}{\sqrt3}-\frac{3712}{\sqrt3}\Bigr)\pi+(4920-5568)\log3\\
&=12992+\frac{388}{3}\sqrt3\,\pi-648\log3,
\end{align*}
so that $Q_3=\frac{3072}{3}-\frac{388}{9}\sqrt3\,\pi+216\log3$, which is \eqref{eq:Q3}.
\end{proof}

The proof shows the structure of Conjecture~7.10: its last three identities are equivalent to the linear relations
\[
3\,Q_3+820\,S_1+7424\,S_2=16064,\qquad Q_4+36\,Q_2=-384,\qquad Q_5-12\,Q_1=-10368
\]
with rational coefficients, which hold by the recurrence alone. The sign in \eqref{eq:Q4} is the sign of $36\,Q_2$ in the second relation.

\section{An independent check of the fourth value}\label{s:sign}
Since the value of $Q_4$ obtained above differs from the printed one, it is worth confirming it without any of the preceding identities. The following enclosure uses only integer arithmetic and a geometric tail estimate.

\begin{proposition}\label{prop:sign}
Let $A_{24}$ be the sum of the terms with $0\le k\le23$ of the series $Q_4$ in \eqref{eq:Q4}. Then
\[
A_{24}=-\frac{174344995192743962948904971608}{431554523838257692411914375}=-403.99297322\ldots,\quad |Q_4-A_{24}|<\frac1{500000}.
\]
In particular $-404<Q_4<-403$, whereas $9\pi/\sqrt2-384>-384$.
\end{proposition}
\begin{proof}
The value of $A_{24}$ is obtained by adding the $24$ rational terms, with $T_k(2,-1)$ computed from \eqref{eq:T}. For the tail, $T_k(2,-1)$ is the constant term of $(x+2-x^{-1})^k$, hence the mean value of $(2+2\ii\sin\vartheta)^k$ over a period, and $|2+2\ii\sin\vartheta|\le2\sqrt2$; thus $|T_k(2,-1)|\le8^{k/2}$. For $k\ge1$ one has $|P_4(k)|\le(625+2125+1735+249)\,k^3=4734\,k^3$, and $\bc{k}\ge4^k/(2k+1)$ because $\bc{k}$ is the largest of the $2k+1$ binomial coefficients $\binom{2k}{i}$, whose sum is $4^k$. With $(2k+1)^2\le9k^2$ and $\sqrt8<3$, the $k$-th term of $Q_4$ is bounded in absolute value by
\[
\mu_k=9\cdot4734\;k^5\Bigl(\frac3{16}\Bigr)^k .
\]
For $k\ge24$, $\mu_{k+1}/\mu_k=\frac3{16}\bigl(1+\frac1k\bigr)^5\le\frac3{16}\bigl(\frac{25}{24}\bigr)^5<\frac14$, so
\[
|Q_4-A_{24}|\le\sum_{k\ge24}\mu_k\le\frac{\mu_{24}}{1-\frac3{16}\bigl(\frac{25}{24}\bigr)^5}=1.5705\ldots\times10^{-6}<\frac1{500000}.
\]
All numbers in this estimate are rational.
\end{proof}

The enclosure gives $-403.992975<Q_4<-403.992971$, in agreement with $-384-9\pi/\sqrt2=-403.99297322\ldots$\,. Table~\ref{tab:numeric} lists the seven sums, truncated after about thirty digits; the values were computed from the series with $260$ terms and agree with the closed forms to more than fifty-five digits.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}cll@{}}
\toprule
sum & \multicolumn{1}{c}{numerical value} & \multicolumn{1}{c}{closed form}\\
\midrule
$S_1$ & $\phantom{-}15.660670553179747401341862709746$ & $5\pi/\sqrt3+6\log3$\\
$S_2$ & $\phantom{-}0.019141101381808806156526943487$ & $(21-2\sqrt3\,\pi-9\log3)/12$\\
$Q_1$ & $\phantom{-}2.079441541679835928251696364374$ & $3\log2$\\
$Q_2$ & $\phantom{-}0.555360367269795780876985123757$ & $\pi/(4\sqrt2)$\\
$Q_3$ & $\phantom{-}1026.715536578019517997872183186$ & $1024+216\log3-\frac{388}{9}\sqrt3\,\pi$\\
$Q_4$ & $-403.992973221712648111571464455$ & $-384-9\pi/\sqrt2$\\
$Q_5$ & $-10343.04670149984196886097964362$ & $36(\log2-288)$\\
\bottomrule
\end{tabular}
\caption{Numerical values of the seven series.}
\label{tab:numeric}
\end{table}

\section{Complements}\label{s:complements}
Theorem~\ref{thm:C} contains more than the three points used so far. This section writes the identities of Theorem~\ref{thm:C} as series with trinomial coefficients, gives four members with integer parameters, and adds two remarks: an integral representation of $U$, and the position of the two series \eqref{eq:unknown} that Sun left open.

\subsection{Series with integer parameters}\label{ss:integer}
The combination $A\,U+C\,DU+G\,KU$ of Theorem~\ref{thm:C} is a single series of the type considered by Sun.

\begin{lemma}\label{lem:classical}
In the situation of Lemma~\ref{lem:ray}, for all complex numbers $A,C,G$,
\begin{equation}\label{eq:classical}
A\,U+C\,DU+G\,KU=\sum_{k=1}^{\infty}\frac{\bigl(A-C+C\,k\bigr)(2k+1)^2+4\,G\,L\,k^3}{k^2(2k+1)^2\bc{k}^{2}}\;T_{k-1}(b,c)\,z^{k-1}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:ray}(i), $A\,U+C\,DU=\sum_{n\ge0}(A+Cn)\,u_n=\sum_{k\ge1}(A-C+Ck)\,u_{k-1}$; by part (iii), $G\,KU=4GL\sum_{k\ge1}\frac{k^3}{(2k+1)^2}u_{k-1}$; and $u_{k-1}=T_{k-1}(b,c)z^{k-1}/(k^2\binom{2k}{k}^2)$ by part (ii).
\end{proof}

For the first curve the result is uniform in the parameter.

\begin{corollary}\label{cor:familyI}
For $0<r\le\frac35$,
\begin{multline}\label{eq:familyI}
\sum_{k=1}^{\infty}\frac{\bigl((1-r^2)^2(2k+1)^2+4r^2k^2\bigr)\,T_{k-1}(1-r^2,-r^2)}{k\,(2k+1)^2\bc{k}^{2}}\Bigl(\frac{16\,r^2}{(1-r^2)(1+r^2)^2}\Bigr)^{k-1}\\
=\frac{(1-r^2)^2(1+r^2)}{8\,r}\,\log\frac{1+r}{1-r}.
\end{multline}
\end{corollary}
\begin{proof}
Take $(b,c,z)=\bigl(1-r^2,\,-r^2,\,16r^2/((1-r^2)(1+r^2)^2)\bigr)$ and $\delta=1+r^2$ in \eqref{eq:ray}. Then $(b+\delta)z/32=z/16$ and $(b-\delta)z/32=-r^2z/16$ are the coordinates $s,t$ of the curve~I, and $L=r^2/((1-r^2)(1+r^2))$. With $A=C=\frac{r}{2(1+r^2)}$ and $G=\frac{r}{2(1-r^2)}$ the numerator in \eqref{eq:classical} is
\[
\frac{r\,k}{2(1+r^2)}\Bigl((2k+1)^2+\frac{4r^2k^2}{(1-r^2)^2}\Bigr)=\frac{r\,k\,\bigl((1-r^2)^2(2k+1)^2+4r^2k^2\bigr)}{2(1+r^2)(1-r^2)^2}.
\]
Now \eqref{eq:CI} and \eqref{eq:classical} give \eqref{eq:familyI} after multiplication by $2(1+r^2)(1-r^2)^2/r$.
\end{proof}

At $r=3-2\sqrt2$ one has $1-r^2=4\sqrt2\,r$ and $1+r^2=6r$; the weight in \eqref{eq:familyI} becomes $4r^2(33k^2+32k+8)$, the homogeneity $T_n(\lambda b,\lambda^2c)=\lambda^nT_n(b,c)$ with $\lambda=r/\sqrt2$ turns $T_{k-1}(1-r^2,-r^2)\,z^{k-1}$ into $T_{k-1}(8,-2)/18^{k-1}$, and \eqref{eq:familyI} is \eqref{eq:Q1}. Rational values of $r$ give series with integer parameters in the same way, on all three curves.

\begin{corollary}\label{cor:examples}
The following identities hold:
\begin{align}
\sum_{k=1}^{\infty}\frac{(73k^2+64k+16)\,T_{k-1}(8,-9)}{k\,(2k+1)^2\bc{k}^{2}}\Bigl(\frac{9}{50}\Bigr)^{k-1}&=\frac{20}{3}\,\log2,\label{eq:ex1}\\
\sum_{k=1}^{\infty}\frac{(52k^2+36k+9)\,T_{k-1}(3,-4)}{k\,(2k+1)^2\bc{k}^{2}}\Bigl(\frac{64}{75}\Bigr)^{k-1}&=\frac{45}{16}\,\log3,\label{eq:ex2}\\
\sum_{k=1}^{\infty}\frac{(396k^3+216k^2-93k-49)\,T_{k-1}(19,-216)}{k^2(2k+1)^2\bc{k}^{2}}\Bigl(\frac{64}{1225}\Bigr)^{k-1}&=\frac{175}{4}\,\arctan\frac13,\label{eq:ex3}\\
\sum_{k=1}^{\infty}\frac{(98441k^3+59424k^2-14088k-9648)\,T_{k-1}(4,-45)}{k^2(2k+1)^2\bc{k}^{2}}\Bigl(\frac{25}{1764}\Bigr)^{k-1}&=\frac{42336}{5}\,\log\frac{14}{9}.\label{eq:ex4}
\end{align}
\end{corollary}
\begin{proof}
For \eqref{eq:ex1} take $r=\frac13$ in \eqref{eq:familyI}: the weight is $\frac{64}{81}(2k+1)^2+\frac49k^2=\frac4{81}(73k^2+64k+16)$, the base is $\frac{81}{50}$, $T_{k-1}(\frac89,-\frac19)=9^{-(k-1)}T_{k-1}(8,-9)$, and the right-hand side is $\frac{80}{243}\log2$. For \eqref{eq:ex2} take $r=\frac12$: the weight is $\frac1{16}(52k^2+36k+9)$, the base is $\frac{256}{75}$, $T_{k-1}(\frac34,-\frac14)=4^{-(k-1)}T_{k-1}(3,-4)$, and the right-hand side is $\frac{45}{256}\log3$.

For \eqref{eq:ex3} take $r=\frac13$ on the curve~II. Then $d=-\frac{14}9$ and
\[
(s,t)=\Bigl(\frac{108}{1225},-\frac{32}{1225}\Bigr),\qquad (A,C,G)=\Bigl(\frac{27}{175},\frac{103}{350},-\frac1{10}\Bigr),\qquad L=\frac4{35}.
\]
This is the point \eqref{eq:ray} for $(b,c,z)=(19,-216,\frac{64}{1225})$ and $\delta=35$. The numerator in \eqref{eq:classical} is $\frac1{350}\bigl((103k-49)(2k+1)^2-16k^3\bigr)=\frac1{350}(396k^3+216k^2-93k-49)$, and \eqref{eq:CII} gives the value $\frac18\arctan\frac13$.

For \eqref{eq:ex4} take $r=\frac45$ on the curve~III. Then $h=\frac{56}{25}$, $g=\frac{14}{9}$ and
\[
(s,t)=\Bigl(-\frac{125}{28224},\frac{25}{3136}\Bigr),\qquad (A,C,G)=\Bigl(\frac{3095}{56448},\frac{5105}{56448},-\frac{85}{2688}\Bigr),\qquad L=-\frac{25}{2016}.
\]
This is the point \eqref{eq:ray} for $(b,c,z)=(4,-45,\frac{25}{1764})$ and $\delta=-14$. The numerator in \eqref{eq:classical} is $\frac{5}{1354752}(98441k^3+59424k^2-14088k-9648)$, and \eqref{eq:CIII} gives the value $\frac1{32}\log\frac{14}9$.
\end{proof}

By Lemma~\ref{lem:pn}(vi) the $k$-th terms of the four series are $O(k\,\varrho^{k})$ with $\varrho=\bigl(\sqrt{|s|}+\sqrt{|t|}\bigr)^2$, which is $\frac9{50}$ and $\frac{12}{25}$ for \eqref{eq:ex1} and \eqref{eq:ex2} and smaller than $\frac{11}{50}$ and $\frac1{40}$ for \eqref{eq:ex3} and \eqref{eq:ex4}. The series are therefore easily checked numerically; the program of Section~\ref{s:code} does so.

\subsection{An integral representation}\label{ss:integral}
The coefficients $c_n$ are squares of moments of a density on the unit interval. This gives a description of $U$ which is not used in the proofs but explains the nature of the function.

\begin{remark}\label{rem:integral}
For $(s,t)\in\Omega$,
\begin{equation}\label{eq:integral}
U(s,t)=\frac14\int_0^1\!\!\int_0^1\frac{\dd x\,\dd y}{\sqrt{1-2Bw+L^2w^2}},\qquad w=(1-x^2)(1-y^2),
\end{equation}
where $(1-2Bw+L^2w^2)^{-1/2}$ stands for the sum of the series $\sum_np_n(s,t)w^n$, which converges uniformly for $0\le w\le1$ by Lemma~\ref{lem:pn}(vi) and is a square root of $(1-2Bw+L^2w^2)^{-1}$ by Lemma~\ref{lem:pn}(ii). Indeed, integration by parts gives $\int_0^1(1-x^2)^n\,\dd x=\frac{2n}{2n+1}\int_0^1(1-x^2)^{n-1}\,\dd x$, hence $\int_0^1(1-x^2)^n\,\dd x=4^n/((2n+1)\binom{2n}{n})$ and
\[
4\,c_n=\Bigl(\int_0^1(1-x^2)^n\,\dd x\Bigr)^2=\int_0^1\!\!\int_0^1w^n\,\dd x\,\dd y ;
\]
summing over $n$ gives \eqref{eq:integral}. Thus $U$ is the integral of an algebraic function over a square.
\end{remark}

\subsection{The two series left open by Sun}\label{ss:open}
The last remark locates the series \eqref{eq:unknown} within the present framework.

\begin{remark}\label{rem:unknown}
In the notation of Section~\ref{s:moments}, the second series in \eqref{eq:unknown} is the moment $\Mo_{\mathrm I}(33n+19)$ at the first special point. The relations available at that point determine $\Mo_{\mathrm I}(P)$ for the polynomials $P$ in the space $\C\,\omega_1+\Lambda_{\mathrm I}(\C[n])$, with $\omega_1$ as in \eqref{eq:Q12mom}: the first summand by \eqref{eq:Q1}, the second by rule (a) of Lemma~\ref{lem:moments}. Since $\Lambda_{\mathrm I}\phi$ has degree $\deg\phi+4$ and $\omega_1$ has degree three, every nonzero polynomial of this space has degree at least three, and the linear weight $33n+19$ is not covered. The first series in \eqref{eq:unknown} is the moment $\Mo(8n+5)$ at the point with $(b,c,z)=(3,-4,-\frac{16}{25})$, which lies in $\Omega$. The triple $(3,-4,\frac{64}{75})$ with the opposite sign of $z$ belongs to the curve~I at $r=\frac12$ and gives \eqref{eq:ex2}. Whether the two series \eqref{eq:unknown} have closed forms of the same kind is not decided by the results above.
\end{remark}

\section{Code and reproducibility}\label{s:code}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{02\_Inverse\_binomials}. Its main file is the program \texttt{verify\_inverse.py}, which requires Python~3 with SymPy (and mpmath for the last block) and is started by \texttt{python3 verify\_inverse.py}; the option \texttt{-{}-exact} skips the numerical block. A run takes less than a minute and ends with the line \texttt{ALL CHECKS PASSED}. Every exact check is an assertion on rational functions, polynomials or algebraic numbers in normal form. The blocks are the following.
\begin{center}\small
\begin{tabular}{@{}c p{128mm}@{}}\toprule
Block & Content\\\midrule
1 & Proposition~\ref{prop:curves}: for the three rows of Table~\ref{tab:curves}, the entries of Table~\ref{tab:aux}, the vanishing of $a_0,\dots,a_3$ in \eqref{eq:acoef}, the values \eqref{eq:Eprime}, and the vanishing of $s,t,A,C,G$ at the initial point.\\[2pt]
2 & The comparisons of rational numbers used in Lemma~\ref{lem:domain} and in the proof of Corollary~\ref{cor:points}.\\[2pt]
3 & Corollary~\ref{cor:points}: the values of $s,t,A,C,G$ at the parameters \eqref{eq:rs}, the last column of Table~\ref{tab:points}, the relation \eqref{eq:rIIIrel} and the two divisibility statements.\\[2pt]
4 & Lemma~\ref{lem:moments}: the polynomial identity used for rule (c), and Table~\ref{tab:moments}.\\[2pt]
5 & Section~\ref{s:proofA}: the polynomials $\sigma_1,\sigma_2$, the two identities below \eqref{eq:PIIImom}, and the solution of \eqref{eq:S12sys}.\\[2pt]
6 & Section~\ref{s:proofB}: the two weight identities, the polynomials $\omega_1,\omega_2$, the identities \eqref{eq:P3id}--\eqref{eq:P5id}, and the final constants.\\[2pt]
7 & Proposition~\ref{prop:sign}: the fraction $A_{24}$, the tail bound, and the three inequalities used for the tail, tested for $1\le k<400$.\\[2pt]
8 & Numerical checks with $40$ to $60$ digits: Theorem~\ref{thm:C} at fourteen parameters, complex ones included; the seven series of Table~\ref{tab:numeric}; the four series of Corollary~\ref{cor:examples}; and \eqref{eq:integral} at one point.\\\bottomrule
\end{tabular}
\end{center}
The package also contains, unchanged, the shorter program \texttt{check\_inverse.py} with which the three curves and the reductions were first verified; it tests the transport equations, the endpoint values, the eliminations and the enclosure of Proposition~\ref{prop:sign} in a different arrangement, in which the reductions are organised around the two-variable identity $\bigl(D+\frac12\bigr)^2KU=L\,(D+1)^3U$ instead of Lemma~\ref{lem:moments}.

A successful run verifies finitely many identities between explicit rational functions, polynomials and algebraic numbers, and finitely many inequalities between rational numbers. The convergence of the series, the termwise differentiation, the transport formula, the choice of the branch of the logarithm and the evaluation of the elementary integrals are proved in the text and do not depend on the programs. The numerical block is a safeguard against errors of transcription and is not part of any proof.

Computer algebra (SymPy) was used to find and to check the polynomial identities, and an AI assistant was used in the preparation and verification of the manuscript; the authors have checked the arguments and take responsibility for the content.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. found the seven evaluations, the three curves and the reductions to the special points. The audit carried out by S.P.M. added the proofs that the curves stay in the domain of convergence, the choice of branches, the parametric families of the third theorem and the statement on signs.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} The identities between rational functions and the data of the three special points were verified in exact arithmetic by the program \texttt{verify\_inverse.py}, written during the audit, and independently by the program \texttt{check\_inverse.py}; every series was compared numerically with its closed form. The authors are responsible for the content.

\end{document}